\documentclass[10pt,leqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{microtype}
\definecolor{Blue}{HTML}{245488}
\definecolor{Teal}{HTML}{00766D}
\definecolor{Ochre}{HTML}{B54A27}
\definecolor{Ink}{HTML}{26394D}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}

\newcommand{\credit}{\author{Eren Ercan}\email{eren321@gmail.com}\date{28 December 2026}}
\newcommand{\opening}{\maketitle\tableofcontents\medskip}
\newenvironment{results}{\par\begingroup\small\noindent\begin{tabular*}{\linewidth}{@{}p{.225\linewidth}@{\extracolsep{\fill}}p{.65\linewidth}r@{}}\toprule Setting & Conclusion & Result\\\midrule}{\bottomrule\end{tabular*}\par\endgroup\medskip}
\tikzset{>=Latex,every node/.style={font=\small},dot/.style={circle,fill=Ink,inner sep=1.9pt}}

\title[Unmarked impact times]{Unmarked impact times determine a convex billiard table}
\hypersetup{pdftitle={Unmarked impact times determine a convex billiard table}}
\credit
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\begin{document}
\begin{abstract}
A unit speed billiard makes $N$ reflections in a bounded time tending to a positive limit. The starting point and angle may change arbitrarily from one run to the next. For a noncircular analytic plane table of positive curvature the elapsed times determine the table up to congruence, even with errors $o(N^{-2})$ and with only four nonzero readings per run, provided the three interior indices sample a sufficiently rich set of triples across runs. This order of accuracy is sharp. For smooth tables a window longer than twice an upper bound on perimeter suffices. At leading order the data determine curvature up to scale. The difference between a chord and its arc recovers the scale, even if the curvature has a shorter period than the perimeter. Equilibrium statistics determine circles as well. In fact the leading tails of signed weighted counts determine every smooth table of positive curvature. For analytic tables two disjoint time intervals per test suffice in any open window. Nonnegative weights leave families of arbitrarily large dimension.
\end{abstract}
\opening
\begin{results}
Unknown launches & Sharp timing threshold and a four-reading design & \ref{unmarked}, \ref{triples}\\
Equilibrium & Recovery from scalar tails, including the radius of a circle & \ref{stats}\\
Short chords & A periodic correction to the logarithm of flight time & \ref{local}\\
Scale & Arclength gained over a curvature period & \eqref{drift}\\
Obstructions & Timing errors, circles and bounded observation windows & \ref{sharp}, \ref{short}\\
Two intervals & Recovery from positivity tests and one magnitude & \ref{two}\\
Weights & Failure for every nonnegative test simultaneously & \ref{positive}\\
\end{results}

\section{Observations}
Let a table be a bounded strictly convex domain in the Euclidean plane with smooth boundary of positive curvature. Motion is at unit speed with specular reflection. A record starts at a contact and has successive elapsed times
\[
                       0=t_0<t_1<\cdots<t_N .
\]
Only the indices and some of the times are known. There is no position or angle measurement. We take any sequence $N\to\infty$ with $t_N\to T\in(0,\infty)$. The set of recorded indices includes $0,N$. Write $K_N\subset[0,1]$ for those indices divided by $N$.

\begin{theorem}\label{unmarked}
Suppose the errors in the recorded times are uniformly $o(N^{-2})$. Each of the following sets of data determines the table up to congruence, with the sole ambiguity that all circles can give the same records.
\begin{enumerate}
\item For analytic tables take any $T>0$. It suffices that some subsequence of $K_N$ converge in Hausdorff distance to an infinite set.
\item For smooth tables of perimeter at most $L$, take $T>2L$ and let the largest gap in $K_N$ tend to zero.
\end{enumerate}
\end{theorem}
For example, in the analytic case one can keep the last time and the times at indices $\lfloor N/j\rfloor$ for $2\le j\le m_N$, where $m_N$ tends to infinity arbitrarily slowly. The data are at a fixed speed. An unknown change of time units would leave a dilation undetermined.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.9cm,y=.91cm]
\begin{scope}
\draw[thick,domain=-2.1:2.1,samples=100]plot(\x,{.29*\x*\x});
\draw[very thick,Blue](-1.76,.8983)--(-.12,.00418)--(1.36,.5364);
\foreach \x in {-1.76,-.12,1.36}\node[dot]at(\x,{.29*\x*\x}){};
\node[Blue]at(.38,.78){$d_i$};
\draw[Teal,very thick,domain=-.12:1.36]plot(\x,{.29*\x*\x});
\node at(0,-.55){$\Delta x_i-d_i\sim\kappa^2d_i^3/24$};
\node at(0,-1.25){One chord};
\end{scope}
\begin{scope}[shift={(3.27,0)}]
\draw[->](-.1,0)--(4.55,0)node[right]{$t$};
\draw[thick,Teal,domain=0:4.2,samples=100]plot(\x,{.95+.4*sin(180*\x)});
\foreach \x in {0,.29,.68,1.03,1.26,1.44,1.62,1.81,2.06,2.37,2.78,3.08,3.31,3.49,3.67,3.86,4.13}{
\draw[thin,Blue!65](\x,0)--(\x,{.95+.4*sin(180*\x)});
\node[dot,fill=Blue]at(\x,{.95+.4*sin(180*\x)}){};}
\draw[<->](0,1.65)--(2,1.65)node[midway,above]{$P$};
\node at(2.18,-.55){$Nd_i\longrightarrow D(t)$};
\node at(2.18,-1.25){Curvature up to scale};
\end{scope}
\begin{scope}[shift={(9.65,0)}]
\draw[->](0,0)--(4.26,0)node[right]{$t$};
\draw[very thick,Blue,domain=0:4,samples=90]plot(\x,{.95+.52*sin(180*\x)});
\draw[very thick,Ochre,dashed,domain=0:4,samples=90]plot(\x,{.95+.52*sin(180*(\x+.25))});
\draw[<->,thick](.25,1.76)--(.5,1.76);
\node[right]at(.59,1.76){$\Delta x$};
\node at(2.05,-.55){$N^2\Delta x\to\int_0^P\kappa^2D^2/24$};
\node at(2.05,-1.25){Advance after one period};
\end{scope}
\end{tikzpicture}
\caption{The parameter $x$ is arclength. Compare the logarithm of a flight time with that at the same phase one curvature period later. Local periodic terms cancel. The shift of the midpoint along the boundary, exaggerated at right, survives at order $N^{-2}$.}
\end{figure}

Now draw the initial state from uniform area in the table times uniform direction, independently. For a continuous compactly supported real function $f$ of time write
\[
                 Y_f=\sum_i f(t_i), \qquad
                 C(f)=\lim_{n\to\infty} n^3\Pr\{Y_f>n\},
\]
using all contacts of the two-sided trajectory and the time origin of the random state. We allow weights of either sign.

\begin{theorem}\label{stats}
The numbers $C(f)$ determine every smooth table up to congruence. For analytic tables it suffices to use weights supported in any one fixed nonempty open interval.
\end{theorem}

The hypotheses concern two different observations. Theorem~\ref{unmarked} permits arbitrary runs and needs the individual readings to second order. Theorem~\ref{stats} uses probabilities and only the leading term of a tail. There is also an intermediate conclusion. The full joint laws of the counts in subintervals of one window determine any analytic table, and any smooth table if the window is longer than $2L$. This follows directly from Theorem~\ref{stats} by approximating continuous weights in each sample to recover their laws. For smooth tables there is a bound on perimeter in this last assertion. Proposition~\ref{short} explains the need for a size condition.

The leading power of curvature in the spacing of impacts is classical in Lazutkin coordinates \cite{Laz,Tab}. The invariants of Marvizi and Melrose \cite{MM} concern lengths of periodic orbits. Buhovsky and Kaloshin \cite{BK} constructed different smooth tables sharing those invariants. Our observations retain the time order of impacts within a run, with no periodicity assumption. In a different experiment a prescribed angle at one prescribed point permits one total time per run \cite{clock}. Here we must separate the unknown initial conditions from the curvature scale.

\section{The spacing of impacts}
Orient arclength $x$ in the direction of a shallow run and denote the positive curvature by $\kappa(x)$. Write $d$ for the length of the outgoing chord. These coordinates are valid for small $d$. Indeed for an arclength increment $l>0$ the chord length divided by $l$ extends smoothly and positively to one at zero. Invert the chord length to obtain $l$. Taylor expansion of the unit speed curve and its tangent gives
\begin{equation}\label{chord}
 l(x,d)=d+\frac{\kappa(x)^2}{24}d^3+O(d^4),\qquad
 \alpha(x,d)=\frac{\kappa(x)}2d+\frac{\kappa'(x)}6d^2+O(d^3),
\end{equation}
where $\alpha$ is the angle from the tangent into the table. For the second formula the tangential and inward components of the chord are $l+O(l^3)$ and $\kappa l^2/2+\kappa'l^3/6+O(l^4)$.

\begin{lemma}\label{local}
Put $h=1/N$ and $F=-\frac23\log\kappa$. On a run as in Theorem~\ref{unmarked} we have $d_i=t_{i+1}-t_i\asymp h$. There is a constant $b\asymp h$ depending on the run and a smooth function $H$ depending only on the local curvature, with every period of $\kappa$, such that
\begin{equation}\label{logs}
        \log d_i=\log b+F(x_i+d_i/2)+d_i^2 H(x_i)+O(h^3).
\end{equation}
Here $x_i$ is the arclength at the start of the flight. For analytic tables $H$ is analytic.
\end{lemma}
\begin{proof}
At the other end of an incoming short chord of length $d$ the angle with the tangent is given by the second formula in \eqref{chord} with the derivative term reversed and all functions evaluated there. Equating this angle to the outgoing angle gives the next contact map
\[
 P(x,d)=\left(x+l(x,d),\ d-\frac{2\kappa'}{3\kappa}d^2+O(d^3)\right).
\]
Short chords have both endpoints on a short arc by compactness and injectivity of the boundary. Reflection keeps the same orientation of the short arc. One flight has length at most $t_N/N$. As long as the flights are short the change in log length per step in either direction is bounded by a constant times that flight length. Summing until a first proposed exit, the bounded total time keeps all lengths comparable. The mean is asymptotic to $Th$.

For the next two orders we give a finite use of the formal invariant construction for billiards. The preserved form is $a\,\dd x\wedge \dd d$ with
\[
         a=\sin\alpha\,\alpha_d=\kappa^2d/4+\kappa\kappa'd^2/4+O(d^3).
\]
Indeed the two endpoint derivatives of length are the negative starting and positive final tangential components of unit velocity. Taking an exterior derivative and using reflection gives preservation.

On formal series in $d$ let $D=P^*-\operatorname{Id}$ and $V=\log P^*=\sum_{j\ge1}(-1)^{j+1}D^j/j$. The operator $D$ raises order by one. On each finite jet $\sum_j\binom{t}{j}D^j$ is polynomial in $t$ and respects multiplication for every nonnegative integer $t$, hence identically. Differentiating at zero shows that $V$ is a vector field. Applying the same argument to the preserved form by substitution in the coordinates, keeping an extra order before differentiation, shows that $\iota_V(a\,\dd x\wedge \dd d)$ is closed. It vanishes at $d=0$. Its primitive vanishing there is
\[
 J(x,d)=\int_0^d a(x,v)V^x(x,v)\,dv .
\]
Thus $VJ=0$ and $P^*J=J$. Since $V^x=d+\kappa'd^2/(3\kappa)+O(d^3)$ by the first two terms of the logarithm, we get
\[
                    J=\frac{\kappa^2d^3}{12}+
                      \frac{\kappa\kappa'd^4}{12}+O(d^5).
\]
All coefficients use just finitely many derivatives of the chord germs. They have the stated periodicity and regularity.

Take $b_i$ to be the positive cube root of twelve times the degree six truncation of $J$ at $(x_i,d_i)$. The defect in $J$ is $O(h^7)$ per step, so $\log b_i=\log b_0+O(h^3)$ through the run. Taking logarithms in the last display gives
\[
 \log d_i=\log b_i+F(x_i)+\tfrac12 d_i F'(x_i)+O(d_i^2).
\]
Keeping the quadratic coefficient and expanding $F(x_i+d_i/2)$ gives \eqref{logs}.
\end{proof}

\section{Recovering the curvature scale}
Pass to a subsequence with a fixed orientation, initial position $a_N\to a$ on an arclength lift and $b/h\to B>0$. Then
\begin{align}
 \frac{d_i}{h}&=D_0(t_i)+o(1),&D_0(t)&=B\ee^{F(a+t)},\label{density}\\
 x_i&=a_N+t_i+h^2 S(t_i)+o(h^2),&
 S(t)&=\frac1{24}\int_0^t\kappa(a+u)^2D_0(u)^2\,du .\nonumber
\end{align}
Indeed \eqref{chord} first gives the arclength formula to $O(h^2)$, yielding the leading flight lengths from \eqref{logs}. Sum \eqref{chord} once more as a Riemann sum. All errors are uniform. Thus the linear interpolant of the $t_i$ at $i/N$ converges to $\tau$ solving
\[
                  \tau'(v)=D_0(\tau(v)),\qquad \tau(0)=0
\]
by elementary Euler convergence. With $m_i=t_i+d_i/2$, the next terms of \eqref{logs} are
\begin{equation}\label{drift}
 \log d_i=\log b+F(a_N+m_i)+h^2
 \left(F'(a+t_i)S(t_i)+D_0(t_i)^2 H(a+t_i)\right)+o(h^2).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{unmarked}]
Use subscripts $1,2$ for the two tables. Pass to simultaneous subsequences as above with the asserted limit of the recording sets. The limiting elapsed times agree on that set, by the error assumption. In the smooth case this is the whole interval. In the analytic case the two solutions extend analytically past both endpoints, so an infinite set suffices. Hence $D_0$ agrees on $[0,T]$. This implies agreement on the line for analytic tables. For smooth tables with perimeters $L_1,L_2$, the first function has period $L_2$ on the line since its difference under this shift vanishes on $[0,T-L_2]$, of length at least $L_1$. The two now agree by $L_2$-periodicity.

Write $F(t)=\log D_0(t)$ for this common function, so $F'_j(a_j+t)=F'(t)$ and the two curvatures are proportional as functions of $t$. If $F$ is constant both tables are circles. Otherwise let $P$ be the least positive period. The existence follows since the periods form a closed proper subgroup of the line containing the perimeter. Write
\[
 K_j(t)=\kappa_j(a_j+t),\quad H_j^*(t)=H_j(a_j+t),\quad
 e_i=t_{1,i}-t_{2,i},\quad \delta_j=a_{j,N}-a_j .
\]
The functions $K_j,H_j^*$ have period $P$. Put
\[
 C_N=\log\frac{b_1 B_2}{b_2 B_1},\quad
 \Delta_N=\delta_1-\delta_2,\quad
 R_N=|C_N|+|\Delta_N|+h^2.
\]
The shift of the phase within each table may converge arbitrarily slowly. Taking their difference before expanding avoids any rate assumption on either shift separately.

Subtract \eqref{drift}. Since both lengths are comparable to $h$, we have
\[
 |d_{1,i}-d_{2,i}|\le C h(R_N+|e_i|+|d_{1,i}-d_{2,i}|).
\]
Absorb the last term. Iterating from $e_0=0$ gives $e_i=O(R_N)$ and $d_{1,i}-d_{2,i}=O(h R_N)$. On a further subsequence let
\[
       (C_N,\Delta_N,h^2)/R_N\longrightarrow (A,B_*,\lambda).
\]
Interpolate $e_i/R_N$ at $i/N$. These functions are uniformly Lipschitz. Every limit $e$ satisfies, with $t=\tau(v)$,
\begin{align}
 e'(v)&=D_0(t)\big[A+F'(t)(B_*+e(v))+\lambda Q(t)\big],\label{linear}\\
 Q(t)&=F'(t)(S_1(t)-S_2(t))
                  +D_0(t)^2(H_1^*(t)-H_2^*(t)).\nonumber
\end{align}
Indeed the difference of the two midpoint arguments is $\Delta_N+e_i+O(hR_N)$. Their common limiting derivative is $F'(t)$. Convert the difference of logarithms to a difference of lengths by multiplying by $h(D_0(t)+o(1))$ and sum over the mesh. This gives the integral of \eqref{linear}.

The errors at recorded indices are $o(h^2)$, so $e$ vanishes on the limiting set of indices. Again continuity or analytic continuation forces $e=0$. Thus
\[
                       A+B_* F'(t)+\lambda Q(t)=0.
\]
The identity holds on $[0,T]$, and everywhere in the analytic case. Since $F'$ is nonconstant there, $\lambda=0$ would imply $A=B_*=0$, contrary to $|A|+|B_*|+\lambda=1$. Subtract the identity at $t$ from that at $t+P$. All periodic terms cancel and we obtain
\[
            F'(t)\int_0^P (K_1^2-K_2^2)D_0^2\,du=0.
\]
There is a point with nonzero derivative in the comparison range. The curvatures are proportional and positive, so the integral gives $K_1=K_2$. Integrating the unit tangent gives congruent curves, with reversal allowed. The bounded domains then agree up to the same congruence.
\end{proof}

\begin{theorem}\label{triples}
For analytic tables and any $T>0$, keep the final time and just
three indexed interior times per run, with the same uniform
$o(N^{-2})$ accuracy. Suppose the set of accumulation points
of the ordered triples of interior indices divided by $N$ has
positive three-dimensional measure. Then the conclusion of
Theorem~\ref{unmarked} holds.
\end{theorem}
\begin{proof}
We use a fact about a smooth family of functions of one variable,
analytic in that variable, depending on at most two real parameters.
The triples of distinct zeros of the nonidentically zero members
form a null set in three dimensions. Indeed stratify by the three
finite orders of vanishing. Equating each derivative one below
the stated order to zero gives an invertible diagonal derivative
in the three arguments. The implicit function theorem gives a
smooth graph over the parameters locally. A countable cover
suffices, and every such image is null.

Fix two candidate tables and the common limit $T$. For each
orientation and phase $a$, the leading profile $\tau$ is already
fixed since its inverse is
\[
        v(t)=\frac{\int_0^t \kappa(a+s)^{2/3}\,ds}
                    {\int_0^T \kappa(a+s)^{2/3}\,ds}.
\]
Thus differences of the two leading profiles have just two phase
parameters for each choice of orientations. Outside a null set
of triples, agreement at the three arguments forces identical
profiles. For any accumulating triple outside that set pass to
a subsequence with convergent phases and fixed orientations.
The readings force this agreement, hence proportional curvature
on the line. Constant curvature gives the circle case.

Otherwise identical leading profiles leave only one continuous
phase parameter. Indeed, after fixing the orientations, one
alignment of the proportional nonconstant curvatures fixes all
the others up to simultaneous translation and shifts by the
least period. The proportionality factor is fixed by the maxima.
It remains to exclude a further null set of triples.

For any such aligned limit the normalized difference of timing
records has a subsequential limit $e$ solving \eqref{linear},
as in the preceding proof. Here $e(0)=e(1)=0$ since the last
reading is retained. Dividing by $D_0(\tau(v))$ gives
\[
 \frac{e(v)}{D_0(\tau(v))}
  =Av+B_*\int_0^v F'(\tau(w))\,dw
       +\lambda\int_0^v Q(\tau(w))\,dw .
\]
The endpoint at one determines $A$. Thus $(B_*,\lambda)$ is
nonzero, and for the zeros of $e$ we need only its projective
direction. Together with the common phase this again gives
two parameters. The family is smooth in these parameters in
local charts and analytic in $v$ by the local construction of
$H$. The same null-set argument applies. Choose an accumulating
triple avoiding both exceptional sets for all orientations.
Then $e$ must vanish identically. The period subtraction in
Theorem~\ref{unmarked} now gives equality of the curvature scales.
\end{proof}

For example, one can cycle through successively finer finite
grids of ordered triples in a fixed interior box, rounding each
triple to the nearest available indices. This design uses no
information about either launch parameter.

\begin{proposition}\label{sharp}
On every bounded observation scale, $O(N^{-2})$ errors can make two noncongruent noncircular analytic tables indistinguishable even at every index. For circles with different radii the records can coincide without error.
\end{proposition}
\begin{proof}
Take a positive nonconstant analytic function $K$ of period one and integral $2\pi$ over a period. For $m=2,3$ prescribe curvature $K(x)/m$ on an arclength circle of length $m$. The tangent turns by $2\pi/m$ per unit, so the displacements of the successive units sum to zero. The curve closes and is strictly convex and simple since the tangent angle increases through precisely $2\pi$. Indeed projection on each normal has a unique maximum and minimum by the angle parametrisation.

Start both curves at $x=0$ with the same first flight length $d_0=\xi/N$, $\xi>0$. Their limiting spacing functions are identical by \eqref{logs}. To justify a uniform time bound here, the degree six invariant used in the lemma keeps the first $N$ flights at lengths comparable to $d_0$. Up to a proposed first exit from $d\le C d_0$ the summed defect is $O_C(Nd_0^7)=o(d_0^3)$, which excludes exit for large fixed $C$ by positivity of the leading coefficient. The constant $\xi$ can prescribe any limiting $T$ by integrating $1/D_0$. In \eqref{drift} at $i=0$ the two midpoints agree, so $C_N=O(h^2)$. Both phase shifts are zero. The difference estimate in the proof gives $\max_i|e_i|=O(h^2)$. Circles admit any common sufficiently small constant chord length throughout each run by choosing the angle separately.
\end{proof}

\section{Unmarked counts at equilibrium}
\begin{proof}[Proof of Theorem~\ref{stats}]
Let the area be $A$ and the perimeter $L$. We first prove
\begin{equation}\label{tail}
 C(f)=\frac{1}{24\pi A}\sum_{\epsilon=\pm1}\int_0^L
   \left(\int_{\R}f(t)\kappa(x+\epsilon t)^{2/3}\,dt\right)_+^3\,dx ,
 \qquad u_+=\max(u,0).
\end{equation}
In the flight containing time zero use the preceding contact $x$, direction along the boundary $\epsilon$, chord length $d$ and elapsed fraction $v\in(0,1)$. For short flights the probability element is
\[
 \frac{1}{2\pi A}\, d\sin\alpha\,|\alpha_d|\,\dd x\,\dd d\,\dd v
            =\frac{\kappa(x)^2 d^2+O(d^3)}{8\pi A}\,\dd x\,\dd d\,\dd v .
\]
This follows by the normal component of velocity through a boundary element and elapsed time $d\,dv$.

If $Y_f>n$, some short flight in a fixed bounded window has length $O(1/n)$. The log length estimate of Lemma~\ref{local} in both directions puts the flight containing zero in the same range. Conversely starting with small $d$, all flights on a fixed window are comparable to $d$. This also excludes finite accumulation, since summable lengths would have bounded total variation of their logarithms. The proof of \eqref{density} on each side of zero gives
\[
       dY_f\ \longrightarrow\ \int f(t)
          \left(\frac{\kappa(x+\epsilon t)}{\kappa(x)}\right)^{2/3}dt
\]
by a Riemann sum. The initial partial flight changes the time origin by at most $d$. Substitute $d=u/n$ in the probability integral. The range of $u$ is bounded on the event, and for fixed $x,v,\epsilon$ the limiting threshold has zero one-dimensional measure. Integrating $u^2$ up to the positive part of this threshold proves \eqref{tail}.

Choose an observation interval $I$ of finite positive length, and a nonzero nonnegative continuous weight $f_0$ compactly supported there. For each oriented phase set
\[
 B(t)=\kappa(x+\epsilon t)^{2/3},\qquad b=\int f_0 B,\qquad \varphi=B/b .
\]
Push the measures $b^3\,dx/(24\pi A)$ on both circles to these profiles in $C(\overline I)$ and add them to obtain $\omega$. For every continuous $g$ compactly supported in $I$ the function
\[
               u\longmapsto C(g-u f_0)
                    =\int\left(\int g\varphi-u\right)_+^3\,d\omega
\]
has fourth distributional derivative equal to six times the law of $\int g\varphi$ under $\omega$. Linear combinations give all finite joint laws by Fourier uniqueness. A countable family of tests approximating evaluations on a dense set determines the measure on continuous functions. Its support is the entire compact set of profiles, since $b>0$.

Take a profile common to two candidate tables. This gives proportional curvatures on $I$ after choosing origins and orientations. For analytic curves they are proportional on the whole line. In the smooth case take $|I|$ larger than the sum of the two perimeters and use the period argument of Section 3. This proves the same implication for any one interval of length greater than $2L_*$ when the perimeters are known to be at most $L_*$.

It remains to determine the scale from the size of the measure. For a circle of radius $R$ the coefficient is $(\int f)_+^3/(6\pi R^3)$. Otherwise let $P$ be the least positive period and normalise the common curvature profile $K$ by $\int_0^P K=2\pi$. The candidates have curvature $K/m$ and perimeter $mP$ for positive integers $m$. In \eqref{tail} the integral in $x$ has $m$ identical periods, and the cube contributes $m^{-2}$. Thus $C(f_0)$ is a known positive constant divided by $m A_m$, where $A_m$ is the candidate area.

To compare these areas put $\theta(x)=\int_0^x K$ and $R(\theta(x))=1/K(x)$, with complex Fourier coefficients $R_j$ of period $2\pi$. At turning angle $t$ candidate $m$ has radius of curvature $mR(mt)$. Its support function $p$ in the outward normal direction, with a fixed shift of the angle origin, satisfies
\[
             p+p''=m R(mt),\qquad
             A_m=\tfrac12\int_0^{2\pi}p(t)m R(mt)\,dt .
\]
Indeed the boundary vector is $p$ times the outward normal plus $p'$ times the oriented unit tangent. Differentiate and use the signed area integral. Fourier expansion gives
\[
    \frac{A_m}{\pi m^2}=|R_0|^2-
          2\sum_{j\ge1,\ mj>1}\frac{|R_j|^2}{m^2j^2-1}.
\]
For an admissible $m=1$ the first coefficient $R_1$ vanishes by closure. Hence the right side is nondecreasing over the admissible indices, and positive. So $m A_m$ increases strictly. This identifies $m$ and then the entire table.
\end{proof}

\begin{proposition}\label{short}
For every finite $T$ there are two noncongruent smooth tables with the same law of all impact times in a window of length $T$ at equilibrium.
\end{proposition}
\begin{proof}
Take a large circle and four equally spaced sites. In small disjoint arcs replace the circle by four distinct smooth inward perturbations, each flat at the ends and small enough in $C^2$ to keep positive curvature. For example use different small multiples of one positive bump analytic inside the arc and flat at its two ends, in the inward radial direction. No changed arc contains a circular subarc, by analytic continuation and the endpoint jets. Choose the radius so large that the four closed regions where changes are allowed are at pairwise distances greater than $4T$. Permute the perturbations by rotations about the centre, choosing an order unrelated by a dihedral symmetry. The long unchanged arcs force any congruence to preserve the original circle and permute the sites dihedrally. Thus the tables are different.

Both areas agree. Partition the initial positions by the $T$-neighbourhoods of the four regions and the remaining set. For the remaining positions no trajectory can reach a change in time $T$, up to a null set. In each neighbourhood the rotation matching its perturbation identifies the table throughout distance $T$ of every initial position there. It also preserves the uniform directions. This matches entire time records with their probabilities. The permutation of boundary pieces is related to the construction in \cite{BK}, where the data are periodic lengths.
\end{proof}

\section{Two time intervals suffice}
The formula \eqref{tail} also holds for bounded weights with compact support and finitely many jumps, by the same Riemann sum argument. Write $\mathbf 1_J$ for an interval indicator.

\begin{theorem}\label{two}
For analytic tables fix any nonempty open time interval $I$. It suffices to know one number $C(\mathbf 1_{J_0})$ for a bounded interval $J_0\subset I$ of positive length, and the answers to
\[
              C(\mathbf 1_{(t_1,t_2)}-u\mathbf 1_{(t_3,t_4)})>0,
               \qquad t_1<t_2<t_3<t_4\text{ in }I,\quad u>0.
\]
Rational endpoints and rational $u$ suffice for the comparisons.
\end{theorem}
\begin{proof}
Write $B_{x,\epsilon}(t)=\kappa(x+\epsilon t)^{2/3}$. By \eqref{tail} and continuity in phase the comparisons determine
\[
 M(t_1,t_2,t_3,t_4)=
       \max_{x,\epsilon}\frac{\int_{t_1}^{t_2} B_{x,\epsilon}}
                                  {\int_{t_3}^{t_4} B_{x,\epsilon}} .
\]
The maximum is locally Lipschitz in the four endpoints by uniform bounds and a positive lower bound on the denominator locally. This also proves the rational assertion.

Suppose two tables have the same observations. At a point of differentiability of $M$ choose any maximising profile $B_j$ for each table and let $D_j$ be its denominator. The derivative of the active quotient equals that of $M$, since the difference has a minimum zero. Its gradient is
\[
             \frac1{D_j}(-B_j(t_1),B_j(t_2), M B_j(t_3),-M B_j(t_4)).
\]
In particular the two profiles agree up to a common positive factor at all four times, for almost every quadruple by Rademacher's theorem.

If there were no proportional pair of profiles on the line, fix the two signs and consider
\[
 G(t;x,y,b)=B_{1,x,\epsilon_1}(t)-b B_{2,y,\epsilon_2}(t),\qquad b>0 .
\]
Each zero has finite order in $t$ by analyticity. For four simultaneous zeros, stratify by the four orders $m_i\ge1$. Near any tuple of those orders the equations $\partial_t^{m_i-1}G(t_i;x,y,b)=0$ express the four times as smooth functions of the three parameters $x,y,b$, by a diagonal invertible derivative. Each stratum admits a countable cover by such charts. Their projected images have four-dimensional measure zero by the dimension bound for locally Lipschitz maps. The countable union over orders and signs still has measure zero, a contradiction. Thus there is a proportional pair on the whole line. The area argument in Theorem~\ref{stats} uses just $C(\mathbf 1_{J_0})$ to determine the scale.
\end{proof}

\begin{theorem}\label{positive}
For each positive integer $p$ there is a smooth $p$-parameter family of pairwise noncongruent analytic tables of equal perimeter and area for which $C(f)$ agrees for every nonnegative weight $f$. This includes counts in arbitrary finite unions of time intervals.
\end{theorem}
\begin{proof}
Let $m=p+2$. With sufficiently small fixed positive $\epsilon_j$ put
\[
 B_\theta(x)=1+\epsilon_0\cos(2x)+
       \sum_{j=1}^{m}\epsilon_j\cos\big((4j+2)x+\theta_j\big),
 \qquad
 \kappa_\theta(x)=c_\theta B_\theta(x)^{3/2},
\]
where $c_\theta>0$ gives total curvature $2\pi$ on $[0,2\pi]$. These are curvatures of analytic tables by the half-turn symmetry as in Proposition~\ref{sharp}. On a small open box with all phases in $(0,\pi)$ they are pairwise noncongruent. Indeed a shift or reversal of arclength carrying one curvature to another must match $c_\theta$ by taking the mean of the two-thirds power. The first harmonic of period $\pi$ then forces the shift to be a multiple of $\pi$. Reversal would negate all phases.

For $f\ge0$ the positive part in \eqref{tail} can be dropped. In the integral of the resulting cube, nonzero frequencies must cancel. There are no triples of nonzero frequencies summing to zero, since after division by two all are odd. Thus only the constant term and opposite pairs contribute. They are phase independent once $c_\theta$ and the area are fixed. This works for interval indicators too, since the Riemann sum proof applies with finitely many jumps.

The map from the box to $(c_\theta,A_\theta)$ is smooth by integration of the unit tangent and the signed area formula. Near a point of maximal differential rank it has constant rank at most two. A local fibre contains a smooth disk of dimension $p$ by the constant rank theorem.
\end{proof}

\begin{question}
Do the numbers $C(\mathbf 1_{J_1}-u\mathbf 1_{J_2})$ for all disjoint bounded intervals $J_1,J_2$ and all $u>0$ determine every smooth strictly convex plane table of positive curvature up to congruence?
\end{question}

\end{document}